\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\hypersetup{pdftitle={Banakh's compact separation cardinals are equal},pdfauthor={Y. T. Miah}}
\newcommand{\qone}{\mathfrak q_1}
\newcommand{\qtwo}{\mathfrak q_2}
\newcommand{\bnum}{\mathfrak b}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cK}{\mathcal K}
\title{Banakh's compact separation cardinals are equal}
\author{Y. T. Miah}
\date{23 December 2026}

\begin{document}
\begin{abstract}
Consider two disjoint subsets of Cantor space, each presented as a union of
compact sets. Banakh's cardinal $\mathfrak q_2$ is the least common bound on the numbers of pieces
on the two sides for which disjoint $F_\sigma$ supersets can fail to exist.
We show that the same threshold is obtained if one side is a set of points:
$\mathfrak q_2=\mathfrak q_1$ in ZFC. The reduction takes place in the
hyperspace of compact sets, where hitting a fixed compact set is a closed
condition. Applying this reduction in both directions and disjointizing
the two $F_\sigma$ hulls gives the required separators. A second argument
uses the bounding number.
\end{abstract}
\maketitle

\section{The separation problem}

Let $Z=2^\omega$ be Cantor space, and write $2^{<\omega}$ for the set of its
finite binary strings. Two subsets $A,B\subseteq Z$ are
\emph{separated by $\sigma$-compact sets} if there are disjoint
$\sigma$-compact sets $S,T\subseteq Z$ with $A\subseteq S$ and $B\subseteq T$.
Since $Z$ is compact and metrizable, its $\sigma$-compact subsets are exactly
its $F_\sigma$ subsets.

In his study of $\sigma$-continuous functions, Banakh introduced two
cardinals that extend the separation characterization of the least size of
a non-$Q$-set \cite[Lemma~1 and p.~4]{Banakh2020}. A $Q$-set is a set of
reals every subset of which is relatively $F_\sigma$; the least size of
a set that fails this property is denoted by $\mathfrak q_0$.
We use Banakh's compact separation definitions:

\begin{definition}\label{def:cardinals}
The cardinal $\qone$ is the least infinite cardinal $\kappa$ for which there
are a set $A\subseteq Z$ and a family $\cB$ of compact subsets of $Z$ such
that
\[
 |A|\leq\kappa,\qquad |\cB|\leq\kappa,\qquad
 A\cap\bigcup\cB=\varnothing,
\]
and $A$ and $\bigcup\cB$ cannot be separated by $\sigma$-compact sets.
The cardinal $\qtwo$ is the least infinite cardinal $\kappa$ for which
there are two families $\cA,\cB$ of compact subsets of $Z$, subject to
\[
 |\cA|\leq\kappa,\qquad |\cB|\leq\kappa,\qquad
 \bigl(\bigcup\cA\bigr)\cap\bigl(\bigcup\cB\bigr)=\varnothing,
\]
whose unions cannot be separated by $\sigma$-compact sets.
\end{definition}

Only the number of pieces is bounded: even one compact piece can have
continuum many points. Members of the same family may meet. It is their
unions on opposite sides that must be disjoint. Taking singletons on the
first side gives $\qtwo\leq\qone$. Banakh asked whether the strict
inequality $\qtwo<\qone$ is consistent with ZFC
\cite[Problem~1, p.~8]{Banakh2020}; his earlier formulation on the
real line lists this as the first alternative of Problem~2
\cite{BanakhMO2019}. The following theorem answers this
part of his question.

\begin{theorem}\label{thm:main}
In ZFC, $\qtwo=\qone$.
\end{theorem}

The main step is to replace each compact member of $\cA$ by its code in a
compact space. For a fixed $B\in\cB$, the codes of compact sets meeting
$B$ form a compact set. Thus the point-versus-compact separation property
at $\qone$ applies to the codes. Projecting the resulting separator back
to $Z$ gives a $\sigma$-compact set containing $\bigcup\cA$ and avoiding
$\bigcup\cB$. Applying the one-sided argument in both directions, we
disjointize the resulting hulls without using the bounding number.
For a second proof one may enlarge the opposite union in the
complement of the first hull using a bounding-number argument, as
at the end of Banakh's proof of Lemma~2 \cite{Banakh2020}.

There are two neighboring comparisons to distinguish. The first is with
$\mathfrak q_0$. Yoffe's preprint \cite[Theorem~1.1]{Yoffe2026} states, relative
to the consistency of ZFC, the existence of a model with
$\qone=\aleph_1<\mathfrak q_0=2^{\aleph_0}=\aleph_2$
(her $k_1$ is our $\qone$). In that particular model $\qtwo=\aleph_1$ was already immediate
from $\aleph_1\le\qtwo\le\qone$. Theorem~\ref{thm:main}
proves the equality without a model assumption. Yoffe's forcing result is
not used in the proof of the ZFC equality.

The second comparison is terminological. Banakh and Bazylevych
\cite{BanakhBazylevych2023} also write $\mathfrak q_i$ for the least
size of a second-countable non-$Q$-space satisfying the separation axiom
$T_i$. For instance, the tree characterization of $\mathfrak q_2$ in
\cite[Theorem~14]{Rodrigues2026} concerns the Hausdorff-space invariant,
not Definition~\ref{def:cardinals}.

\section{Bounding and enlargement}

For $f,g\in\omega^\omega$, write $f\leq^*g$ if $f(n)\leq g(n)$ for all
but finitely many $n$. The bounding number $\bnum$ is the least size of
a family in $\omega^\omega$ with no common upper bound for $\leq^*$.
Every countable family $\{g_j:j\in\omega\}$ has such a bound: one may take
$g(n)=\max_{j\leq n}g_j(n)$. In particular, $\bnum$ is uncountable.

\begin{lemma}\label{lem:q-b}
We have $\qone\leq\bnum$.
\end{lemma}

\begin{proof}
We use the Baire-space example in the proof of
\cite[Theorem~2]{BMZ2014}, where it gives $\mathfrak q_0\le\bnum$.
Here the countable complement is presented as singleton compacta.
Let $U\subseteq\omega^\omega$ be unbounded for $\leq^*$, with
$|U|=\bnum$. The map
\[
 \theta(f)=0^{f(0)}1\,0^{f(1)}1\,0^{f(2)}1\cdots
\]
is a homeomorphism from $\omega^\omega$ onto the subspace $E\subseteq Z$
of sequences having infinitely many entries equal to $1$. Here $0^m$
denotes a string of $m$ zeros. The set $Q=Z\setminus E$ is countable.

Suppose there were a $\sigma$-compact set $S$ with
$\theta(U)\subseteq S\subseteq E$. Write $S=\bigcup_{j\in\omega}C_j$,
where each $C_j$ is compact in $Z$. Each $C_j$ is also compact as a subset
of $E$, so $\theta^{-1}(C_j)$ is compact in $\omega^\omega$. Its projection
onto each discrete coordinate is finite. Consequently there is a function
$g_j\in\omega^\omega$ that bounds every member of $\theta^{-1}(C_j)$
pointwise; for an empty compact set choose $g_j=0$. The diagonal bound
$g(n)=\max_{j\leq n}g_j(n)$ eventually dominates every member of $U$,
a contradiction.

It follows that $\theta(U)$ and $Q$ cannot be separated by
$\sigma$-compact sets. Regard $Q$ as the union of its singleton compact
sets. Both relevant sizes are at most $\bnum$, so
Definition~\ref{def:cardinals} gives $\qone\leq\bnum$.
\end{proof}

The next elementary form of the bounding argument keeps track of compact
pieces, even when their union is large. It is also a case of the
classical Hurewicz hull characterization
\cite[Theorem~5.7]{JMSS1996}. Indeed, for a sequence of countable
open covers, compactness gives a finite initial covering segment
for each compact piece at each stage. One eventual bound on these
lengths makes the resulting finite selections cover each point at
all but finitely many stages, the Hurewicz property. We give a direct
construction of the hull.

\begin{lemma}\label{lem:enlarge}
Let $X$ be a compact zero-dimensional metrizable space, let $G\subseteq X$
be a $G_\delta$ set, and let $\cK$ be a family of compact subsets of $X$
such that $|\cK|<\bnum$ and $\bigcup\cK\subseteq G$. There is a
$\sigma$-compact set $S$ satisfying
\[
 \bigcup\cK\subseteq S\subseteq G.
\]
\end{lemma}

\begin{proof}
Write $G=\bigcap_{i\in\omega}O_i$ with each $O_i$ open in $X$. A countable
clopen base gives an increasing exhaustion
$O_i=\bigcup_{m\in\omega}O_{i,m}$ by clopen subsets of $X$.
For each $K\in\cK$ and $i\in\omega$, compactness gives an index
$f_K(i)$ such that $K\subseteq O_{i,f_K(i)}$.
Because $|\cK|<\bnum$, choose $h\in\omega^\omega$ with
$f_K\leq^*h$ for every $K\in\cK$.

Let $\mathcal F_h$ be the countable set of all functions in
$\omega^\omega$ that differ from $h$ at only finitely many coordinates.
For $k\in\mathcal F_h$, put
\[
 C_k=\bigcap_{i\in\omega}O_{i,k(i)}.
\]
This is a closed subset of the compact space $X$, and $C_k\subseteq G$.
For each $K\in\cK$, raise the finitely many entries of $h$ at which
$f_K(i)>h(i)$ to obtain $k\in\mathcal F_h$ with $f_K(i)\leq k(i)$ for
every $i$. Then $K\subseteq C_k$. Hence
$S=\bigcup_{k\in\mathcal F_h}C_k$ has the required properties.
\end{proof}

\section{Compact codes and the proof of the equality}

For $s\in2^{<\omega}$ let $[s]=\{x\in Z:s\subseteq x\}$, where
$s\subseteq x$ means that $s$ is an initial segment of $x$. We work in
the compact product
\[
 W=2^{2^{<\omega}},
\]
which is homeomorphic to $Z$ because $2^{<\omega}$ is countably infinite.
For a compact set $K\subseteq Z$, its code $c_K\in W$ is given by
\[
 c_K(s)=1\quad\Longleftrightarrow\quad K\cap[s]\ne\varnothing.
\]
The empty compact set has the all-zero code.

\begin{lemma}\label{lem:codes}
The set of codes of compact subsets of $Z$ is the closed subset
\[
 H=\{c\in W:c(s)=\max\{c(s0),c(s1)\}\text{ for every }s\in2^{<\omega}\}.
\]
For $c\in H$, write
\[
 K_c=\{x\in Z:c(x\mathbin{\upharpoonright}n)=1
                    \text{ for every }n\in\omega\}.
\]
Then $c\mapsto K_c$ and $K\mapsto c_K$ are inverse correspondences.
Moreover, the incidence relation
\[
 I=\{(c,x)\in H\times Z:x\in K_c\}
\]
is closed.
\end{lemma}

\begin{proof}
Each equation defining $H$ involves only three coordinates, so it defines
a clopen subset of $W$. Their intersection $H$ is closed and compact.
Every code $c_K$ satisfies these equations because
$[s]=[s0]\cup[s1]$.

For $c\in H$, the set $K_c$ is closed in $Z$. If $c(s)=1$, the defining
equation allows us to extend $s$ successively through nodes with value
$1$. Every initial segment preceding $s$ also has value $1$. The resulting
branch belongs to $K_c\cap[s]$. Conversely, a branch in $K_c\cap[s]$
forces $c(s)=1$. Thus $c_{K_c}=c$.

For a compact set $K$, clearly $K\subseteq K_{c_K}$. If
$x\in K_{c_K}$, every cylinder about $x$ meets $K$, and closedness of $K$
gives $x\in K$. Hence $K_{c_K}=K$.

Finally, if $(c,x)\notin I$, some finite initial segment
$s=x\mathbin{\upharpoonright}n$ satisfies $c(s)=0$. The condition that
the $s$-coordinate of a code is $0$, together with $x\in[s]$, gives an
open neighborhood disjoint from $I$. Thus $I$ is closed.
\end{proof}

Two compactness consequences will be used. If $B\subseteq Z$ is compact,
then
\begin{equation}\label{eq:hit}
 T_B=\{c\in H:K_c\cap B\ne\varnothing\}
\end{equation}
is compact: it is the projection onto $H$ of the closed subset
$I\cap(H\times B)$ of the compact space $H\times B$. Also, if
$C\subseteq H$ is compact, then
\begin{equation}\label{eq:union}
 \bigcup_{c\in C}K_c
\end{equation}
is compact, since it is the projection onto $Z$ of $I\cap(C\times Z)$.
This is the compact-union principle for the Vietoris hyperspace,
classically treated in \cite[Theorem~2.5.2]{Michael1951}; the closed
incidence proof here covers the empty compactum as well.

\begin{proposition}[One-sided hyperspace separation]\label{prop:one}
Let $\lambda<\qone$ be infinite, and let $\cA,\cB$ be families of at
most $\lambda$ compact subsets of $Z$ with disjoint unions. There is an
$F_\sigma$ subset of $Z$ which contains $\bigcup\cA$ and misses
$\bigcup\cB$.
\end{proposition}
\begin{proof}
In the code space $W$, consider the set of points
$P=\{c_A:A\in\cA\}$ and the family of compact sets
$\mathcal T=\{T_B:B\in\cB\}$. Equation~\eqref{eq:hit} shows that every
member of $\mathcal T$ is compact in $W$. The assumed cross-disjointness
gives $P\cap\bigcup\mathcal T=\varnothing$.

The defining separation property below $\qone$ is invariant under a
homeomorphism of Cantor space. Apply it in $W$ to $P$ and
$\bigcup\mathcal T$. There is a $\sigma$-compact set $D'\subseteq W$
containing $P$ and disjoint from $\bigcup\mathcal T$. Intersecting with
the closed set $H$, write
\[
 D'\cap H=\bigcup_{j\in\omega}C_j,
\]
with each $C_j$ compact. By \eqref{eq:union}, the set
\[
 D=\bigcup_{j\in\omega}\ \bigcup_{c\in C_j}K_c
\]
is $\sigma$-compact in $Z$. It contains $\bigcup\cA$. If $D$ met a member
$B\in\cB$, some code $c\in D'\cap H$ would lie in $T_B$, contrary to
the choice of $D'$. Therefore
\[
 \bigcup\cA\subseteq D\subseteq Z\setminus\bigcup\cB.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take disjoint unions of width $\lambda<\qone$. Apply Proposition~\ref{prop:one} in both directions.
The resulting $F_\sigma$ hulls $D_0,D_1$ each miss the opposite
union, though they can meet elsewhere. Enumerate their closed pieces
together as $(F_j)_{j<\omega}$, retaining their side labels.
The disjoint pieces $F_j\setminus\bigcup_{i<j}F_i$ are $F_\sigma$:
an open set in a metric space is $F_\sigma$. Their union on each
side still contains that side's original compact sets, since none
of their points belonged to an opposite-side piece. This is the
elementary $F_\sigma$ reduction principle
\cite[\S22.C, Theorem~22.16]{Kechris1995}, applied after the
hyperspace step, not to the original compact codes. Thus no family of width $\lambda<\qone$ witnesses the
definition of $\qtwo$, and $\qone\leq\qtwo$. The reverse inequality
follows from singleton compact sets, as observed above.
\end{proof}

\begin{remark}
For an alternative argument, take disjoint unions as in Proposition~\ref{prop:one} and choose the
one-sided hull $D$ it supplies. The complement $G=Z\setminus D$ is
$G_\delta$. Since
$|\cB|\leq\lambda<\qone\leq\bnum$ by Lemma~\ref{lem:q-b},
Lemma~\ref{lem:enlarge} gives a $\sigma$-compact set $S$ with
$\bigcup\cB\subseteq S\subseteq G$. The sets $D$ and $S$ separate the
two unions.
\end{remark}

\begin{remark}
A separator in the code space cannot simply be projected on both sides.
For $x\ne y$, the codes of $\{x\}$ and $\{x,y\}$ form
disjoint singleton sets of codes, but the unions they represent both
contain $x$. It is the avoidance of the \emph{hit sets} $T_B$, not
disjointness between sets of codes, that makes the first projection work.
Nor do we need to lift an arbitrary pointwise hull back to the codes:
a countable union covering every point of a compactum need not
have any single member containing that compactum.
\end{remark}

In fact the two-direction argument gives a witness-level statement.
Start with any two inseparable unions of compacta. Code the members
of the first family as points and the opposite-side hit sets as
compacta, and make the reverse coding as well. In at least one
coding, \emph{no single} $F_\sigma$ set can contain the coded points
and miss the compact hit sets: otherwise projection gives the two
one-sided hulls just disjointized. The sizes have not increased.
At the cardinal level this last threshold is already implicit in
Banakh's formula \cite[Remark~1, p.~8]{Banakh2020}
$\qone=\max\{\kappa:\kappa\le\mathfrak b_\kappa\}$.
Here $\mathfrak b_\kappa$ is the least size of a point set in an
intersection of fewer than $\kappa$ open subsets of $\mathbb R$
that has no $\sigma$-compact hull in that intersection. Since
$\mathfrak b_\kappa$ is nonincreasing, the least infinite $\lambda$
with $\mathfrak b_{\lambda^+}\le\lambda$ is exactly $\qone$.
For a real-line witness, restrict to a compact interval with no hull,
pull the forbidden closed pieces back along a Cantor surjection onto
the interval, and lift each designated point. A hull upstairs projects
to one downstairs; conversely Cantor space embeds as a closed subset of
$\mathbb R$. The point-side cardinal identity is therefore not new.
Our reduction converts any two inseparable compact families into at
least one directed code obstruction, not necessarily two.

The converse fails. Take all compact subsets of disjoint countable
dense $Q_0,Q_1\subset Z$; their unions are already disjoint
$F_\sigma$ sets. A directed hull for side $i$ would yield, by
\eqref{eq:union}, compact $C_n$ missing $Q_{1-i}$, every compact
subset of $Q_i$ lying in some $C_n$. Fix $q\in Q_i$ and choose
$q_n\in Q_i\cap[q\mathbin{\upharpoonright}n]\setminus C_n$:
otherwise $C_n$ contains the cylinder by density and meets $Q_{1-i}$.
Then $\{q\}\cup\{q_n:n<\omega\}$ is compact in $Q_i$ but contained
in no $C_n$. Both directions fail without a width bound.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical research investigations directed by the author. OpenAI's GPT-6 Pro was used in earlier manuscript preparation, and GPT-6.2 Astra was used in further literature review and revision.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}